\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}

\newcommand{\fbs}{\operatorname{fbs}}
\newcommand{\cnt}{\operatorname{cnt}}

\title{Polynomials bounded at the integers and the row constant\\of bounded low-degree functions}
\author{Sebastian Senge\\Independent Researcher}
\date{11 November 2026}

\begin{document}
\maketitle

\begin{abstract}
A row of a function $f\colon\{-1,1\}^n\to[-1,1]$ at a point $x$ is a vector $a\ge 0$ with $|f(x)-f(x^S)|\le\sum_{i\in S}a_i$ for every set $S$ of coordinates. Every such $f$ of degree $d$ has rows of cost $c\,d^2$ at every point for $c=\pi^2/2$, and the best constant $c^*$ is known to satisfy $2\le c^*\le\pi^2/2$; its value was asked for in [1]. Equivalently, the fractional block sensitivity of bounded functions satisfies $\fbs(f)\le(\pi^2/4)\deg(f)^2$ [2]. We show $c^*\le 3.4454$, that is, $\fbs(f)\le 1.7227\deg(f)^2$. The proof keeps the composition argument of [2] but replaces the polynomial that is bounded on an interval by one that is bounded only at the integers $0,1,\dots,N$, which is all the argument uses. We show that the least degree $m(N)$ of such a polynomial with $p(0)=1$ and $p(1)=-1$ gives $c^*\le 2\liminf m(N)^2/N$, construct polynomials with $m(N)^2/N\to 2.625^2/4$ from a band-limited function, and verify the required inequalities in high-precision decimal arithmetic. Numerically, $m(N)^2/N\to 1/0.582$, so the method gives about $3.435$ at best. The improvement carries over to the constant in the influence bound of [1].
\end{abstract}

\section{Introduction}

For $x\in\{-1,1\}^n$ and $S\subseteq[n]$ write $x^S$ for $x$ with the signs on $S$ changed. A \emph{row} of $f$ at $x$ is a vector $a\in[0,\infty)^n$ with $|f(x)-f(x^S)|\le a(S)=\sum_{i\in S}a_i$ for every $S$, and $\|a\|_1$ is its cost [1, Definition 2.3]. Rows are fractional certificates. Reference [1] proves that every $f\colon\{-1,1\}^n\to[-1,1]$ of degree at most $d$ has a coordinate of influence at least a constant times $\mathrm{Var}(f)^{5/2}/d^6$. Its two inputs are a bound $K$ on the cost of rows at every point and the bound $L(f)\le 2d^2$ on the sum of the mean absolute increments [3]. Call $c$ admissible if every $f\colon\{-1,1\}^n\to[-1,1]$ of degree at most $d$ has, at every point, a row of cost at most $c\,d^2$, for all $n$ and $d$. Reference [1, Sec.~9.5] asks for the infimum $c^*$ of the admissible numbers and notes $2\le c^*\le\pi^2/2$. The upper bound follows by linear programming duality [1, Proposition 6.7] from the bound
\[
\fbs(f)\le\frac{\pi^2}{4}\deg(f)^2
\]
for the fractional block sensitivity of bounded functions [2, Theorem 3.3], which in turn follows a strategy for Boolean functions from [4]. The lower bound comes from a symmetric example [1, Sec.~9.4].

\begin{theorem}\label{thm:main}
$c^*\le 3.4454$. Equivalently, every $f\colon\{-1,1\}^n\to[-1,1]$ satisfies $\fbs(f)\le 1.7227\deg(f)^2$.
\end{theorem}

With $K=3.4454\,d^2$ and $L(f)\le 2d^2$ in [1, Theorem 1.4], every $f\colon\{-1,1\}^n\to[-1,1]$ of degree $d$ has a coordinate $j$ with
\[
\mathrm{Inf}_j(f)\ge \frac{\sqrt{15}}{250\cdot 3.4454^2}\,\frac{\mathrm{Var}(f)^{5/2}}{d^6}\ge 1.30\cdot 10^{-3}\,\frac{\mathrm{Var}(f)^{5/2}}{d^6},
\]
against about $6.36\cdot10^{-4}$ with the bounds of [2, 3].

\paragraph{Idea.} The proof of [2] composes $f$ with a polynomial $\theta$ of the number of flipped blocks through a coordinate. That number is an integer between $0$ and the multiplicity $N$ of the list of blocks, and $\theta$ must map $0\mapsto 1$, $1\mapsto -1$ and stay in $[-1,1]$. The polynomial used, $T_m(1-2(1-\cos(\pi/m))x)$ with $T_m(\cos t)=\cos(mt)$, is bounded on the whole interval $[0,N]$, which needs $m^2\approx\pi^2N/4$. A polynomial that only has to be bounded at the integers can overshoot between $1$ and $2$, where no integer lies, and so it can have smaller degree. Define
\[
m(N)=\min\{\deg p:\ p(0)=1,\ p(1)=-1,\ |p(j)|\le 1\ \text{for } j=0,1,\dots,N\}.
\]

\begin{theorem}\label{thm:red}
$c^*\le 2\liminf_{N\to\infty} m(N)^2/N$.
\end{theorem}

\begin{proposition}\label{prop:cons}
$\liminf_{N\to\infty} m(N)^2/N\le 2.625^2/4$.
\end{proposition}

Theorems~\ref{thm:red} and Proposition~\ref{prop:cons} give $c^*\le 2.625^2/2=3.4453125$, which is Theorem~\ref{thm:main}. Conversely $m(N)^2\ge N$, since $x\mapsto p(|x|)$ on $N$ bits would otherwise contradict [3]. So the method cannot reach $c^*=2$. Linear programs give $N_{\max}(m)/m^2\to 0.582$ for the largest $N$ with $m(N)\le m$ (Table~\ref{tab:nmax}), so $2/0.582\approx 3.435$ seems to be the limit of the method.

\section{The reduction}

\begin{lemma}[{[3, Theorem 3.3]}]\label{lem:fhkl}
If $G\colon\{-1,1\}^k\to[-1,1]$ has degree at most $D$, then $\sum_{b=1}^k|G(\mathbf 1)-G(\mathbf 1^{b})|\le 2D^2$.
\end{lemma}

\begin{lemma}\label{lem:list}
Let $f\colon\{-1,1\}^n\to[-1,1]$ have degree at most $d$, let $x\in\{-1,1\}^n$, and let $S_1,\dots,S_k$ be a list of blocks in which every coordinate lies in at most $N$ blocks. If $p$ has degree $m$, $p(0)=1$, $p(1)=-1$ and $|p(j)|\le 1$ for $j=0,\dots,N$, then $\sum_b|f(x)-f(x^{S_b})|\le 2d^2m^2$.
\end{lemma}

\begin{proof}
This is [1, Lemma 6.4] with the polynomial replaced. For $w\in\{-1,1\}^k$ let $\cnt_i(w)=\sum_{b:\,i\in S_b}(1-w_b)/2$ and $\theta_i(w)=p(\cnt_i(w))$. Let $\tilde f$ be the multilinear extension of $f$, which is bounded by $1$ on $[-1,1]^n$ [1, Lemma 6.2], and put $G(w)=\tilde f(x_1\theta_1(w),\dots,x_n\theta_n(w))$. On the cube, $\cnt_i(w)$ is an integer in $[0,N]$, so $|\theta_i(w)|\le 1$ and $|G(w)|\le1$. Each $\theta_i$ has degree at most $m$ in $w$ and each term of $\tilde f$ has at most $d$ factors, so $\deg G\le dm$. Finally $G(\mathbf 1)=f(x)$ and $G(\mathbf 1^b)=f(x^{S_b})$, since the counts are $0$, respectively $1$ on $S_b$ and $0$ elsewhere. Lemma~\ref{lem:fhkl} gives the claim.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:red}]
Fix $f$, $x$ and a fractional packing $\kappa$ ($\kappa_S\ge0$, $\sum_{S\ni i}\kappa_S\le 1$). Put $t_S=|f(x)-f(x^S)|$ and $\Lambda=\sum_S\kappa_St_S$. For $N\ge 1$ list each $S$ exactly $k_S=\lfloor N\kappa_S\rfloor$ times. Lemma~\ref{lem:list} gives $\sum_Sk_St_S\le 2d^2m(N)^2$, so $N\Lambda\le 2d^2m(N)^2+\sum_St_S$. Dividing by $N$ along a sequence realising the lower limit gives $\Lambda\le 2d^2\liminf m(N)^2/N$. The largest $\Lambda$ over packings is the least cost of a row at $x$, by linear programming duality [1, Proposition 6.7].
\end{proof}

\section{The construction}

Let $K(s)=\big(\sin(\tau s/2)/(\tau s/2)\big)^2$. Its frequency transform is a triangle supported on $[-\tau,\tau]$, and $K(s)\le (2/(\tau|s|))^2$. For $a, b_k\in\mathbb R$ and $0\le t_k\le T$ put
\[
\Psi(s)=\sum_k b_k\big[K(s-t_k)+K(s+t_k)\big],\qquad \Phi(s)=a\cos(\tau s)+\Psi(s),\qquad B=\sum_k|b_k|.
\]
For $J\ge2$ and $S>T+1$ let
\[
M=\max\Big(\max_{2\le j\le J}|\Phi(\sqrt j)|,\ \sup_{\sqrt J-1\le s\le S}|\Phi(s)|,\ |a|+2B\big(\tfrac{2}{\tau(S-T)}\big)^2\Big),\quad \alpha=\frac{2}{\Phi(0)-\Phi(1)},\quad \beta=1-\alpha\Phi(0).
\]

\begin{proposition}\label{prop:phi}
If $\alpha>0$ and $\alpha M+|\beta|<1$, then $m(N)\le\lfloor\tau\sqrt N/2\rfloor$ for all large $N$.
\end{proposition}

\begin{proof}
Let $c=\sqrt N/2$, $m=\lfloor c\tau\rfloor$ and
\[
g(\varphi)=a\cos(m\varphi)+\sum_{\ell\in\mathbb Z}\Psi\big(c(\varphi+2\pi\ell)\big).
\]
Since $\Psi(s)=O(s^{-2})$ and $\hat\Psi$ is continuous with support in $[-\tau,\tau]$, the sum converges absolutely and uniformly and equals $(2\pi c)^{-1}\sum_{k}\hat\Psi(k/c)e^{ik\varphi}$ with only $|k|\le c\tau$ present. Hence $g$ is an even trigonometric polynomial of degree at most $m$, and $q(x)=g(\arccos(1-2x/N))$ is a polynomial of degree at most $m$.

The integer $j\in[0,N]$ corresponds to $\varphi_j=2\arcsin\sqrt{j/N}$ and $s_j=c\varphi_j=\sqrt N\arcsin\sqrt{j/N}$. Then $s_j\ge\sqrt j$, and $s_j\to\sqrt j$ for fixed $j$. For $\varphi\in[0,\pi]$ the terms with $\ell\ne0$ have $|\varphi+2\pi\ell|\ge(2|\ell|-1)\pi$ and add up to at most $\varepsilon_N=\sum_{\ell\ge1}4B\big(2/(\tau(c(2\ell-1)\pi-T))\big)^2\to0$. Since $c\tau-1<m\le c\tau$, $|a\cos(m\varphi)-a\cos(\tau s)|\le|a|s/c$ with $s=c\varphi$, which tends to $0$ uniformly for $s\le S$. Hence:
\begin{itemize}
\item $g(\varphi_0)\to\Phi(0)$, $g(\varphi_1)\to\Phi(1)$, and $g(\varphi_j)\to\Phi(\sqrt j)$ for $2\le j\le J$;
\item for $j>J$, $s_j>\sqrt J-1$, and $|g(\varphi_j)|\le M+o(1)$ uniformly in $j$, by the second entry of $M$ for $s_j\le S$ and the third for $s_j>S$.
\end{itemize}
With $\alpha_N=2/(g(\varphi_0)-g(\varphi_1))$ and $\beta_N=1-\alpha_Ng(\varphi_0)$, the polynomial $p=\alpha_Nq+\beta_N$ has $p(0)=1$, $p(1)=-1$ and $\max_{2\le j\le N}|p(j)|\le\alpha_N(M+o(1))+|\beta_N|\to\alpha M+|\beta|<1$.
\end{proof}

The statement is asymptotic: with the coefficients below, $p$ first works for $N$ of order $10^5$.

\begin{proof}[Proof of Proposition~\ref{prop:cons}]
Take $\tau=2.625$, $t_k=k/8$ for $k=0,\dots,160$ (so $T=20$), $J=150$, $S=90$, and $a,b_k$ from a linear program that keeps $|\Phi|$ below $1$ on the constraint set while fixing $\Phi(0)=1$ and $\Phi(1)=-1$. In 50-digit decimal arithmetic, with sine and cosine computed by series after reduction modulo $2\pi$ and an allowance of $10^{-30}$ per value, we evaluate $\Phi(0)$, $\Phi(1)$, $\Phi(\sqrt j)$ for $2\le j\le J$, and $\Phi$ on a grid of step at most $0.02$ on $[\sqrt J-1,S]$. Between grid points the error of linear interpolation is at most $h^2\sup|\Phi''|/8$, and $|\Phi''|\le\tau^2|a|+\frac{7}{12}\tau^2B$ because $|(\sin z/z)'|\le\frac12$ and $|(\sin z/z)''|\le\frac13$ (write $\sin z/z=\int_0^1\cos(tz)\,dt$). The result is $a=0.99808$, $B=1.1563$, $\alpha=1.0000$, $|\beta|<10^{-10}$ and $\alpha M+|\beta|=0.99860<1$. Proposition~\ref{prop:phi} gives $m(N)\le\lfloor 2.625\sqrt N/2\rfloor$ for large $N$.
\end{proof}

\section{Numbers}

Table~\ref{tab:nmax} lists the largest $N$ for which a polynomial of degree $m$ with $p(0)=1$, $p(1)=-1$ and $|p(j)|\le1$ for $j=0,\dots,N$ exists, from linear programs, together with the value $2/(m^2(1-\cos(\pi/m)))$ for the polynomial that is bounded on the whole interval.

\begin{table}[h]
\centering
\begin{tabular}{l|ccccccccccc}
$m$ & 1&2&3&4&5&6&8&10&20&40&60\\\hline
$N_{\max}(m)$ & 1&3&6&10&15&21&38&58&233&932&2096\\
$N_{\max}(m)/m^2$ & 1.000&0.750&0.667&0.625&0.600&0.583&0.594&0.580&0.583&0.583&0.582\\
whole interval & 1.000&0.500&0.444&0.427&0.419&0.415&0.411&0.409&0.406&0.406&0.405
\end{tabular}
\caption{Largest $N$ for degree $m$.}\label{tab:nmax}
\end{table}

The extremal polynomials take the value $-1$ at both $x=1$ and $x=2$ and dip below $-1$ between them. For $m=4$, $p(x)=1+x(x-5)^2(x-10)/72$, and $p+1=(x-1)(x-2)(x-8)(x-9)/72$. For $n\le5$ an exact enumeration of the vertices of the packing polytope shows that the largest least row cost over all $f$ of degree $d$ equals the largest value over packings by single coordinates, which [3] bounds by $2d^2$. Whether $c^*=2$ remains open.

\section*{Use of AI}

The results, the proofs, the scripts and this text were developed with Claude Opus 5.5 (Anthropic), under the direction of the author.

\section*{Code}

The scripts \texttt{cert.py} (the certificate), \texttt{jump.py} (Table~\ref{tab:nmax}) and \texttt{exact.py} (small cases) are at \url{https://github.com/ssenge/ResearchResults}, folder \texttt{fractional-row-constant}. They need numpy and scipy.

\section*{References}

\begin{enumerate}
\item[{[1]}] D. Turturean. A proof of the Aaronson--Ambainis conjecture. arXiv:2611.09773 (2026).
\item[{[2]}] A. Agarwal, S. Ben-David. Oracle separations for the quantum-classical polynomial hierarchy. arXiv:2410.19062 (2024); ITCS 2026.
\item[{[3]}] Y. Filmus, H. Hatami, N. Keller, N. Lifshitz. On the sum of the $L_1$ influences of bounded functions. Israel J. Math. 214, 167--192 (2016); arXiv:1404.3396.
\item[{[4]}] A. Anshu, S. Ben-David, S. Kundu. On query-to-communication lifting for adversary bounds. CCC 2021; arXiv:2012.03415.
\end{enumerate}

\end{document}